\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A Disproof of Euler's Convergence Conditions for Mean Proportionals},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={Leonhard Euler, mean proportionals, Khovanskii matrix, spectral radius, equidistribution}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}

\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Euler's conditions for mean proportionals]{A Disproof of Euler's Convergence Conditions\\ for Mean Proportionals}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25753521}{10.5281/zenodo.25753521}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dens}{\operatorname{dens}}
\newcommand{\e}{\mathrm e}
\newcommand{\lat}[2]{\begin{quote}\itshape #1\par\smallskip\noindent\normalfont \textquotedblleft#2\textquotedblright\end{quote}}
\begin{document}
\begin{abstract}
In Euler's algorithm for extracting $s=R^{1/d}$, the largest error among the $d$ adjacent ratios decreases at every inexact step. Yet each ratio loses accuracy with natural density $\pi^{-1}\arctan((s-1)\cot(\pi/d))$ for $d\ge3$, rational $R>1$, irreducible $X^d-R$ over $\mathbb Q$ and positive rational initial data. We give the density of losses by a factor exceeding $M\ge1$ and count how many ratios lose accuracy together. For Khovanskii's matrix we give the sharp signed threshold, the exact rate for each nonconstant entry ratio and an integer selection rule, complementing M\"uller's real optimum. We disprove Euler's claim that positive weights are necessary and his unrestricted square-root comparison. We verify our mathematical results in Lean.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\section{How often does an error grow?}
Euler describes the progression as a whole as approaching geometric proportion \cite[\S11]{E}. To measure individual errors, let $d\ge2$, $R>1$, $s=R^{1/d}$ and $\omega=\exp(2\pi i/d)$. Set
\[
 Sx=(x_1,\ldots,x_{d-1},Rx_0)^{\mathsf T},\qquad
 T_1=I+S+\cdots+S^{d-1}.
\]
Starting with $x^{(0)}>0$, put $x^{(n+1)}=T_1x^{(n)}$ and define
\[
 q_{k,n}=\frac{(Sx^{(n)})_k}{x^{(n)}_k},\qquad E_{k,n}=|q_{k,n}-s|,\qquad 0\le k<d .
\]
Since $S$ commutes with $T_1$, each $q_{k,n+1}$ is an average of the old ratios with strictly positive weights proportional to $(T_1)_{kj}x^{(n)}_j$. The product of the old ratios is $R$, so the smallest and largest ratios straddle $s$ unless all equal $s$. Every new ratio lies strictly between the two old extremes when these differ. In particular $\max_k E_{k,n}$ strictly decreases whenever positive.

\begin{theorem}\label{frequency}
Suppose $d\ge3$, $R>1$ is rational, $X^d-R$ is irreducible over $\mathbb Q$ and the initial entries are positive rationals. For every $k$ and every $M\ge1$,
\begin{equation}\label{tail}
 \dens\{n:E_{k,n+1}>M E_{k,n}\}
 =\frac1\pi\arctan\frac{2M|\Im w|}{M^2-|w|^2},
 \qquad w=\frac{s-1}{s\omega-1}.
\end{equation}
In particular, the natural density of steps that increase the error is
\begin{equation}\label{density}
 p=\frac1\pi\arctan\!\left((s-1)\cot\frac{\pi}{d}\right).
\end{equation}
\end{theorem}

\begin{corollary}\label{joint}
Let $p_M$ denote the right side of \eqref{tail}. Put $g=\gcd(2,d)$, $m=d/g$, $L=\lfloor mp_M\rfloor$ and $f=mp_M-L$. The number of indices $k$ with $E_{k,n+1}>M E_{k,n}$ equals $gL$ with density $1-f$ and $g(L+1)$ with density $f$. All other counts together have density zero.
\end{corollary}

\subhead{The cube root of two}
For $R=2$ irreducibility follows from Eisenstein's criterion. With $d=3$ we have $p\approx4.7414\%$ and $3p<1$. Thus two or more simultaneous losses have density zero. Some ratio loses accuracy on about $14.2241\%$ of steps. Since \eqref{tail} is positive for every $M\ge1$, each ratio suffers arbitrarily large error increases in relative terms.
\newpage
\section{Proof of the frequency formula}
\begin{proof}[Proof of Theorem~\ref{frequency}]
Put $z_j=s\omega^j$ for $0\le j<d$. By Fourier inversion the coefficient of the vector $(z_j^k)_{k=0}^{d-1}$ in the starting column is
\[
 A_j=\frac1d\sum_{k=0}^{d-1}x^{(0)}_k z_j^{-k}.
\]
None vanishes, since multiplication by $dz_j^{d-1}$ gives a nonzero rational polynomial of degree less than $d$ evaluated at $z_j$. Also $A_0>0$. The eigenvalues of $T_1$ are $\lambda_j=\sum_{k=0}^{d-1}z_j^k=(R-1)/(z_j-1)$. The largest in modulus after $\lambda_0$ are $\lambda_1$ and $\lambda_{d-1}$ because $|s\omega^j-1|$ increases strictly with $\min(j,d-j)$. Write $w=\lambda_1/\lambda_0=\rho\e^{i\theta}$, $0<\rho<1$. In $(S-sI)x^{(n)}$ the term for $j=0$ cancels. Dividing its $k$th entry by $x^{(n)}_k\sim A_0s^k\lambda_0^n$ gives
\begin{equation}\label{phase}
 q_{k,n}-s=C\rho^n\bigl(\cos(n\theta+\phi+2\pi k/d)+o(1)\bigr),
 \qquad C\e^{i\phi}=\frac{2A_1(z_1-s)}{A_0},\quad C>0 .
\end{equation}

We claim $\theta/\pi$ is irrational. Otherwise $w/\bar w=(s\omega^{-1}-1)/(s\omega-1)$ is a root of unity. By irreducibility a $\mathbb Q$-embedding of $\mathbb Q(s,\omega)$ into $\mathbb C$ sends $s$ to $s\omega$ and $\omega$ to $\omega^\ell$ for some $\ell$ coprime to $d$. The embedding exists first on $\mathbb Q(s)$ and extends because $\mathbb C$ is algebraically closed. The image of the quotient has modulus different from one, since
\[
 \cos(2\pi(1-\ell)/d)-\cos(2\pi(1+\ell)/d)
 =2\sin(2\pi/d)\sin(2\pi\ell/d)\ne0 .
\]
This contradicts preservation of roots of unity.

By equidistribution of an irrational rotation \cite{W} modulo $\pi$, \eqref{phase} reduces the density to the probability that
$|\Re w\cos t-\Im w\sin t|>M|\cos t|$ for uniform $t$ modulo $\pi$. The equality set is finite. Outside arbitrarily small neighborhoods of it the comparison is unchanged for all sufficiently large $n$. Since $\tan t$ has the standard Cauchy law, the probability is
\[
 1-\frac1\pi\left(\arctan\frac{M-\Re w}{|\Im w|}
                 +\arctan\frac{M+\Re w}{|\Im w|}\right).
\]
Both arctangents lie in $(0,\pi/2)$ and the product of their arguments is greater than one since $M>|w|$. Their sum is therefore obtuse. The tangent addition formula gives \eqref{tail} with no branch ambiguity. At $M=1$,
\[
 \frac{2|\Im w|}{1-|w|^2}
 =\frac{2s(s-1)\sin(2\pi/d)}{2s(1-\cos(2\pi/d))}
 =(s-1)\cot(\pi/d).
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{joint}]
Modulo $\pi$, the set $|\Re w-\Im w\tan t|>M$, with the point $\pi/2$ restored, is one open arc of length $\pi p_M$. The phases in \eqref{phase} contribute $m$ equally spaced points, each with multiplicity $g$. Away from endpoints an arc of this length contains $L$ or $L+1$ distinct points. Under uniform rotation each point belongs to it with probability $p_M$, so the mean count before multiplicities is $mp_M=L+f$. The two probabilities must be $1-f$ and $f$. The union of the endpoint sets for all $k$ is finite. The same neighborhood argument handles the $o(1)$ errors simultaneously.
\end{proof}

\subhead{A finite exception}
Density zero need not mean impossible. With $d=4$, $R=2$ and initial column $(1,2,3,4)^{\mathsf T}$, steps five and six give the respective columns
\[
 (7404,8805,10471,12452)^{\mathsf T},\qquad
 (39132,46536,55341,65812)^{\mathsf T}.
\]
Only the wraparound ratio loses accuracy. Indeed, for successive ratios $u,v>0$ the sign of the change in squared error is the sign of $(v-u)((u+v)^4-32)$. Yet the counts of positive density are zero and two.
\newpage
\section{The diagonal parameter in Khovanskii's matrix}
We now allow any real $R>1$ and any integer $d\ge2$. Change only the diagonal, setting
\[
 T_a=aI+S+\cdots+S^{d-1},\qquad A=T_a^{\mathsf T},\qquad a\in\mathbb R .
\]
For Khovanskii's matrix $A$ \cite{K}, McLaughlin and Sury \cite[Thm.~9, (18)]{MS} prove for $a>0$
\begin{equation}\label{entry}
 \frac{(A^n)_{ij}}{(A^n)_{uv}}\longrightarrow s^{j+u-i-v}.
\end{equation}
They note that some $a<0$ work, discuss the difficulty of finding the sharp bound and leave the fastest choice unresolved \cite[p.~11]{MS}. We require eventual definition of all ratios.

The real optimum already appears in M\"uller's analysis of Euler's method. His system \cite[p.~475, (3)]{Mu}, with $p>0$ and $q=pR$, has matrix $pT_{1/p}$. The scalar cancels from all entry ratios. On p.~486 he minimizes all the squared mode factors at $p=(1+s)/(R+s)$. This gives exactly the real optimum below. His parameter restriction leaves the signed case to be addressed.

Write $\lambda_j=a+\sum_{k=1}^{d-1}z_j^k$ for $0\le j<d$.
\begin{theorem}\label{threshold}
Write $B=(R-1)/(s^2-1)$, $c_a=a-1+B$ and $h=sB$. All the limits \eqref{entry} hold if and only if
\begin{equation}\label{bound}
 a>1-B.
\end{equation}
At equality all eigenvalues have equal modulus. In \eqref{bound}, every ratio in \eqref{entry} with $i-j\not\equiv u-v\pmod d$ has the same exponential rate
\[
 \limsup_{n\to\infty}\left|\frac{(A^n)_{ij}}{(A^n)_{uv}}-s^{j+u-i-v}\right|^{1/n}
 =\rho(a):=\max_{1\le j<d}|\lambda_j/\lambda_0|.
\]
All other ratios are exact whenever defined. The unique real optimum satisfies
\begin{equation}\label{opt}
 a_*=\frac{R+s}{1+s},\qquad \rho(a_*)=\cos(\pi/d)\,\rho(1),\qquad
 \rho(1)=\frac{s-1}{|s\omega-1|}.
\end{equation}
For an integer optimum compare the floor and ceiling of $a_*$. For any admissible $a<b$, the sign of $\rho(b)-\rho(a)$ is the sign of $c_a c_b-h^2$.
\end{theorem}

\subhead{The signed threshold}

M\"uller's equations (39)--(40) \cite[pp.~485--486]{Mu} give the squared factors for $p>0$. Their rational continuation to $p=1/a<0$ already implies the signed bound. Indeed for $\lambda_0\ne0$ and $D_j=|s\omega^j-1|^2$ one obtains
\[
 1-|\lambda_j/\lambda_0|^2=
 \frac{4s(R-1)(s^2-1)c_a\sin^2(\pi j/d)}
 {D_j\,((a-1)(s-1)+R-1)^2}.
\]
Theorem~\ref{threshold} covers the singular cases and gives an exact comparison of integers. Barbero, Cerruti and Murru \cite{BCM} give a general dominance test and consider optimization over the full coefficient vector. Here only the diagonal varies.

\subhead{An error that grows more than fivefold}
At $a=1$ the iteration reduces to Euler's. With $d=3$ and $R=2$, continuing his table \cite[\S14]{E} from $(1,1,1)^{\mathsf T}$ gives
\[
 u=q_{0,15}=\frac{609638200}{483870160},\qquad
 v=q_{0,16}=\frac{2345474521}{1861604361}.
\]
Cubing gives $u<(v+6u)/7<\sqrt[3]{2}<(v+5u)/6<v$. Hence $5E_{0,15}<E_{0,16}<6E_{0,15}$, even as the largest of the three errors decreases.
\newpage
\section{A circle and the rate of each ratio}
\begin{proof}[Proof of Theorem~\ref{threshold}]
The vectors $(z_j^k)_{0\le k<d}$ form a Vandermonde basis of eigenvectors of $S$. Since $z_j^d=R$, all eigenvalues of $T_a$ lie on one circle,
\begin{equation}\label{circle}
 \lambda_j=a-1+\frac{R-1}{s\omega^j-1}
 =c_a+h u_j,\qquad u_j=\frac{s-\omega^j}{s\omega^j-1},\qquad |u_j|=1 .
\end{equation}
Indeed the numerator and denominator of $u_j$ have equal moduli. Only $u_0$ is $1$. Thus $|\lambda_0|^2-|\lambda_j|^2=2c_a h(1-\Re u_j)$, giving strict dominance exactly in \eqref{bound} and equality throughout at its endpoint.

Set $D=\diag(1,s,\ldots,s^{d-1})$. For $\lambda_0\ne0$ write $H_n=\lambda_0^{-n}D^{-1}T_a^n D$. Fourier inversion gives
\begin{equation}\label{ft}
 d(H_n)_{ij}=1+\sum_{t=1}^{d-1}(\lambda_t/\lambda_0)^n\omega^{t(i-j)} .
\end{equation}
Under strict dominance $H_n$ tends to the matrix with all entries $1/d$. Transposition and diagonal rescaling give \eqref{entry}. Conversely \eqref{entry} makes all ratios of entries of $H_n$ tend to one. Each row sums to one, so each entry tends to $1/d$. Inverting \eqref{ft} forces $(\lambda_t/\lambda_0)^n\to0$ for $t\ne0$. If $\lambda_0=0$, rows of $D^{-1}T_a^nD$ sum to zero for $n\ge1$. Dividing a row by one of its entries would give a sum tending to $d$, an impossibility.

Suppose $c_a>0$. For $t\ne0$,
\[
 |\lambda_t/\lambda_0|^2=1-2(1-\Re u_t)\,\frac{c_a h}{(c_a+h)^2}.
\]
The ordering of these moduli is independent of $a$. At $a=1$ it follows from $|s\omega^t-1|^2=(s-1)^2+4s\sin^2(\pi t/d)$ that precisely $t=1,d-1$ maximize them. Subtracting the displayed formula at $a$ from that at $b>a$ gives the sign of $(c_b-c_a)(c_ac_b-h^2)$. Hence the factor decreases strictly up to $c_a=h$ and increases strictly thereafter. Solving gives $a_*>1$. At this point $|\lambda_t/\lambda_0|=|1+u_t|/2=(s-1)|\cos(\pi t/d)|/|s\omega^t-1|$, proving \eqref{opt}.

It remains to show that no nonconstant ratio converges exponentially faster. Let $r,t$ be the residues of $j-i,v-u$ modulo $d$. If $r=t$, \eqref{ft} gives exactness. For $r\ne t$, write $e_n$ for the error in \eqref{entry}. We prove the equivalent rate criterion
\[
  e_n/b^n\longrightarrow0\quad\Longleftrightarrow\quad b>\rho(a)
  \qquad (b>0).
\]
In fact, up to a fixed nonzero factor and division by a sequence tending to one, $e_n/b^n$ equals
\[
  \sum_{k=1}^{d-1} C_k (z_k')^n,\qquad
  C_k=\omega^{kr}-\omega^{kt},\qquad z_k'=\lambda_k/(b\lambda_0).
\]
For $b>\rho(a)$ each term tends to zero. Conversely, the $z_k'$ are distinct by \eqref{circle}, and $C_1\ne0$. If the sum tends to zero, apply successively the operators $y_n\mapsto y_{n+1}-z_k'y_n$ for $2\le k<d$. Each preserves convergence to zero and removes one term. What remains is
$C_1\prod_{k=2}^{d-1}(z_1'-z_k')(z_1')^n$.
Hence $|z_1'|<1$, as required. This also covers the single term for $d=2$. Taking $b$ above and below $\rho(a)$ gives the stated limsup, since a strictly smaller limsup than $b$ forces $e_n/b^n\to0$ by geometric comparison.
\end{proof}

For $d=3$ we recover the bound $a>-s^2/(1+s)$ and the optimum of \cite[Thms.~1--2]{MS}. The real optimum halves the unweighted factor in that case. For $R=2$ in every dimension, $1<a_*<2$ and $c_1 c_2=h^2$. Thus the integers $1$ and $2$ tie even though $a_*<3/2$.

\subhead{Why a limsup is natural}
Two members of the leading pair can nearly cancel at a particular step. The rate describes the exponential envelope of the absolute error. It does not order the accuracy of two choices of $a$ at each fixed power. For example, at $R=2$ and $d=3$ the ratio $A_{00}/A_{10}=a$ has target $2^{1/3}$. At the first step $a=1$ is closer than $a=2$, although their exponential factors agree.
\newpage
\section{A negative weight in Euler's own construction}
To insert four geometric means between $1$ and $R>1$, Euler \cite[\S23]{E} takes weighted sums over the five consecutive blocks of length five in
\[
  x_0,\ x_1,\ x_2,\ x_3,\ x_4,\ Rx_0,\ Rx_1,\ Rx_2,\ Rx_3 .
\]
Of the five modes from $z^5=R$, the four nonreal ones must become negligible relative to the positive-root mode. Euler writes \cite[p.~261]{O}
\lat{illam evanescentiam locum non habere, nisi indices $\alpha,\beta,\gamma,\delta,\varepsilon$ sint positivi}{That vanishing does not occur unless the weights $\alpha,\beta,\gamma,\delta,\varepsilon$ are positive.}
Positive weights suffice by the strict triangle inequality. Read literally, the necessity already fails on reversing all signs, which leaves ratios unchanged. Even $(0,1,1,1,1)$ works by Theorem~\ref{threshold}. To avoid both degeneracies we require mixed signs, no zero weights and strict positive order at every step.

\begin{theorem}\label{five}
For $R=2$, weights $(-1,1,1,1,1)$ and initial column $(5,6,7,8,9)^{\mathsf T}$, the iterates satisfy
\[
  0<x_0<x_1<x_2<x_3<x_4<2x_0
\]
at every step. All five adjacent ratios, including $2x_0/x_4$, tend to $2^{1/5}$.
\end{theorem}
\begin{proof}
Let $Sx=(x_1,x_2,x_3,x_4,2x_0)^{\mathsf T}$. Since $S^5=2I$, the update $T$ satisfies
\[
 T=-I+S+S^2+S^3+S^4,\qquad T^2=9I+4S+3S^2+2S^3+S^4.
\]
Thus $T^2$ is entrywise positive. The first update gives $(25,28,32,37,43)^{\mathsf T}$.
The gap vectors $(S-I)x$ before and after this update are $(1,1,1,1,1)^{\mathsf T}$ and $(3,4,5,6,7)^{\mathsf T}$. As $T$ commutes with $S-I$, both entries and gaps stay positive by induction in steps of two.

For every $s>1$,
\[
 s^5-2s^2+1=(s-1)(s^4+s^3+s^2-s-1)>0 .
\]
Hence $B>2$ in degree five, so $a=-1$ satisfies \eqref{bound} for every $R>1$. For $R=2$, apply \eqref{ft} to $D^{-1}x$. The limiting constant is $\tfrac15\sum_{k=0}^4 x_k s^{-k}>0$. Undoing $D$ gives the five ratio limits.
\end{proof}

\subhead{The square-root comparison}
Euler first imagines a nearly correct mean, then allows the differences $a,b$ to be chosen at will (\emph{pro lubitu}) and writes \cite[\S3]{E}, \cite[p.~242]{O}
\lat{seu fractio $\frac{ar+b}{a+b}$ propius ad valorem $\sqrt r$ accedet quam fractio $\frac ba$.}{In other words, the fraction $(ar+b)/(a+b)$ will come closer to the value $\sqrt r$ than the fraction $b/a$.}
Take $r=35$ and $b/a=3$. The new fraction is $19/2$. Its distance from $\sqrt{35}$ is larger, since the midpoint $25/4$ exceeds $\sqrt{35}$. This can occur after the iteration has already started. Indeed, $16\mapsto 3\mapsto 19/2$.

More generally, with $s=\sqrt r>1$ and $x=b/a>0$, one has
\[
 F(x)=\frac{r+x}{1+x},\qquad F(x)-s=-\frac{s-1}{1+x}(x-s),\qquad
 \frac{F(x)-s}{F(x)+s}=\frac{1-s}{1+s}\frac{x-s}{x+s}.
\]
Thus every positive start converges. For $x\ne s$ the absolute error grows exactly when $x<s-2$. It decreases strictly for every inexact positive start when $1<r\le4$, and locally for each fixed $r$. There is no uniform relative neighborhood as $s$ varies. Taking $x=s-3$ with $s>4$ gives an increase even though $|x-s|/s=3/s\to0$.

In the proof of Proposition~I, Euler says that the ratio of differences deviates \emph{more} from the target than $b/a$ does \cite[pp.~241--242]{O}. With $(a,b,c)=(1,6,9)$ and target $3$, the reverse holds,
\[
 \left|\frac{c-b}{b-a}-3\right|=\frac{12}{5}<3=\left|\frac ba-3\right|.
\]
\newpage
\section{Earlier results and scope}
\subhead{Oscillations and frequencies}
M\"uller \cite[\S3]{Mu} studies exceptional starts, and Schmidt \cite{Sch} treats projective iteration. \`Eskin \cite{Esk,Es} treats the unweighted algorithm. His Theorem~2 in \cite{Es} already relates the eventual sign of the error to a sine with linearly advancing phase. The point here is to prove irrationality of the phase increment in units of $\pi$, then derive \eqref{tail} and the simultaneous counts. A real start can suppress the leading pair entirely, as $x_k^{(0)}=s^k$ illustrates.

Gary Detlefs observed losses and recoveries \cite[p.~8]{Det}. Berend and Kumar \cite{BK} study consecutive ratios of second-order recurrences. Kelmendi \cite{Kel} treats positivity densities for recurrences. Indeed, for $M=1$, successive ratios $u,v$ give the sign test $(v-u)((v+u)^d-2^dR)>0$. Clearing positive denominators gives a rational recurrence by closure under sums and products.

\subhead{Historical scope}
Dutka \cite{Dut} lists Euler's memoir. Lorey \cite{Lor} and Krafft \cite{Kra} also studied Euler's method. Their full texts were unavailable to us. We make no priority claim for the counterexamples or for the real optimum.

\subhead{Verification}
The attached \texttt{MeanProportionals.zip} contains the Lean~4 source and axiom report. The proofs start from the cyclic extension $x_{k+d}=Rx_k$. They derive the field embedding, irrational phase, leading term and both density laws from the hypotheses of Theorem~\ref{frequency}. Iterating the basis columns gives the matrix criterion and the entrywise limsup in Theorem~\ref{threshold}. The files also verify the parameter comparisons, Theorem~\ref{five} and the square-root criterion.

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with mathematical arguments, literature searches, computation, formalization and drafting. The author directed the research and is responsible for the final content.\par}

\end{document}